\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=26mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tikz,fancyhdr,fancyvrb}
\usepackage[hidelinks]{hyperref}

\newcommand{\TitleFirst}{The Minimum Asymmetric Steps Problem}
\newcommand{\TitleSecond}{on Rectangular Grids}
\newcommand{\PaperTitle}{\TitleFirst\space\TitleSecond}
\newcommand*{\PaperAuthor}{Yueguan Wang}
\newcommand{\PaperDate}{December 17, 2026}
\newcommand*{\PaperEmail}{etsurin1028@gmail.com}

\title{\PaperTitle}
\author{\PaperAuthor\footnotemark[1]\\[3pt]
{\small\href{mailto:\PaperEmail}{\texttt{\PaperEmail}}}}
\date{\PaperDate}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb{R}}
\newcommand{\G}{G_{m,n}}
\newcommand{\ax}{\mathcal{A}}

\hypersetup{
  pdftitle={\PaperTitle}, pdfauthor={\PaperAuthor},
  pdfsubject={Discrete geometry and combinatorial optimization}
}
\newcommand{\codesize}{\fontsize{8.8pt}{10.65pt}\selectfont}
\newcommand{\head}[1]{\par\medskip\noindent{\bfseries #1}\enspace}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begin{center}
    {\LARGE\bfseries \TitleFirst\\[3pt]\TitleSecond}\par\medskip
    {\large\@author\par}\smallskip{\small\@date}
  \end{center}}
\makeatother

\begin{document}
\maketitle
\setlength{\parskip}{1pt}
\enlargethispage{4pt}
\footnotetext[1]{This work was conducted independently
and is unrelated to the author's professional duties.}
\setcounter{footnote}{1}
\begin{abstract}
We introduce the Minimum Asymmetric Steps Problem (MASP).
We delete points one at a time from a finite planar set, minimizing the
number of steps that leave no axis of reflection. The axis may change
at each step. MASP-R also permits preliminary single-point relocations
anywhere in the plane under the same rule.

Let $D(m,n)$ and $F(m,n)$ be the minimum costs on an $m\times n$ grid
in MASP and MASP-R, respectively. For $n\ge5$ we prove
$D(2,n)=D(3,n)=\lfloor\frac{n}{2}\rfloor$.
With relocations, $F(2,n)=0$ for all $n$, whereas $F(m,n)=\Theta(n)$
for each fixed $m\ge3$. On squares, $\frac{D(n,n)}{n^2}$ tends to
$\frac{1}{2}$. We also exhibit a component of infinite diameter in the
graph of symmetry-preserving relocations.

For the $4\times6$ grid we obtain $D(4,6)=5$ and \mbox{$2\le F(4,6)\le3$}
by construction and finite computation. A schedule of cost two would
require at least eight relocations.
\end{abstract}
\section{The Tea Bottle Problem}
\label{sec:intro}
A courier delivers a box of tea. You cut away the cardboard, leaving twenty-four
bottles standing on the floor in their original four rows of six. You take the front left bottle. The gap bothers you, so the
next morning you take the front right one. The arrangement is symmetric again.

Taking one bottle a day, how often must you leave the rest without an axis of reflection?
Could rearranging the bottles before the first drink help if every move that leaves
them asymmetric counts too?

Let $S\subset\R^2$ be finite. Write $\chi(S)=0$ if some line $L$ satisfies $\rho_L S=S$,
where $\rho_L$ is reflection in $L$, and $\chi(S)=1$ otherwise. The line may change at each
step. For a schedule $\sigma=(S_0,\ldots,S_T)$ ending at $S_T=\varnothing$, define
\[
 \mathcal C(\sigma)=\sum_{t=1}^{T}\chi(S_t).
\]
The initial state is uncharged and $\chi(\varnothing)=0$. We call a step
\emph{free} if its resulting state is symmetric and \emph{charged} otherwise.

\head{Definition 1 (Minimum Asymmetric Steps Problem, MASP).} Given $S_0$, minimize
$\mathcal C$ over the family $\mathcal D(S_0)$ of schedules deleting one point per step.

\head{Definition 2 (MASP with Relocations, MASP-R).} Minimize $\mathcal C$ over $\mathcal
R(S_0)$, allowing any finite number of relocations before the first deletion. Each moves one
point to an unoccupied position anywhere in the plane. Once deletions start, only deletions
are allowed.

For the unit grid $\G=\{0,\ldots,n-1\}\times\{0,\ldots,m-1\}$, write
\[
 D(m,n)=\min_{\sigma\in\mathcal D(\G)}\mathcal C(\sigma),\qquad
 F(m,n)=\min_{\sigma\in\mathcal R(\G)}\mathcal C(\sigma).
\]
Both minima exist by well-ordering. Zero relocations are allowed, so $0\le F(m,n)\le
D(m,n)$. For the tea bottles we obtain $2\le F(4,6)\le3<5=D(4,6)$.
\clearpage
\setlength{\parskip}{3pt}
\subsection*{Main results and organization}
The first question concerns the cost of deletion from a given board.
The second asks how much one can save by moving points before the
first deletion, after accounting for the cost of the moves themselves.

\head{Deletion alone.}
Section~\ref{sec:deletion} expresses $D$ in terms of a longest chain
of symmetric subsets. For each mirror, we generate candidates by intersecting the
current set with its reflection or, if the set is invariant, by
removing one reflection orbit.
Section~\ref{sec:fixed} solves the problem for a prescribed family
of dihedral mirrors and measures the cost of reaching a new axis.

Section~\ref{sec:limits} determines both the two-row and the three-row
costs, including the small exceptions. In particular,
\[
 D(2,n)=D(3,n)=\left\lfloor\frac{n}{2}\right\rfloor
 \qquad(n\ge5).
\]
A direct count of deletions from the outer rows proves the lower bound.
The key constraint is that consecutive symmetric records can force the
deleted point to be the center of its row. On squares we use three-term
arithmetic progressions in deletion order to prove
\[
               \lim_{n\to\infty}\frac{D(n,n)}{n^2}=\frac{1}{2}.
\]

\head{Preliminary relocations.}
Section~\ref{sec:wide} shows that two rows can be emptied at zero cost.
For three or more rows we obtain
\[
   \frac{n}{32}\le F(m,n)\le D(m,n)\le\frac{mn}{2}
   \quad\text{if}\quad
   \begin{cases}
      m=3,\quad n\ge40,\\
      m\ge4,\quad n\ge8m+32.
   \end{cases}
\]
The lower bound follows by tracking the populations of pairs of rows,
including points moved outside the initial grid. Thus adding a third
row leaves the deletion cost unchanged for $n\ge5$, yet changes the
cost with relocations from zero to linear growth.

\head{Free moves and reachability.}
Section~\ref{sec:graph} studies the graph whose edges are relocations
between symmetric configurations. It gives a component of infinite
diameter and a criterion for identifying points that must remain occupied
along every free continuation. With a bound on the number of relocations,
feasibility is decidable over the whole plane.

\head{The original twenty-four bottles.}
Section~\ref{sec:schedule} returns to the \(4\times6\) grid. We prove that \(D(4,6)=5\) and establish the bounds
\[
2\le F(4,6)\le 3.
\]
We give an explicit schedule of cost three and show that any schedule of cost two must incur both charges during the relocation phase and leave at least eight original grid sites unoccupied before the first deletion. Whether \(F(4,6)=2\) or \(3\) remains open. Section~\ref{sec:literature} discusses related work and further questions.
\clearpage

\section{Symmetric subsets and deletion orders}\label{sec:deletion}
\subsection{Chains of symmetric subsets}\label{sec:chains}
Let $G$ be a finite reflection-symmetric set of $N$ points. Write $D(G)$
for its deletion optimum and $\mathcal S(G)$ for its symmetric subsets,
ordered by inclusion. Let $L(G)$ be the maximum number of sets in a chain,
including $\varnothing$ and $G$.

\begin{prop}\label{prop:chains}
For every such $G$, $D(G)=N+1-L(G)$.
\end{prop}
\begin{proof}
A deletion order visits $N+1$ states. Its symmetric states form a chain
in $\mathcal S(G)$, so at least $N+1-L(G)$ states cost one. The initial
state costs zero. Conversely, a longest chain contains both endpoints.
Read it in decreasing order. Between successive members $S\supsetneq T$,
delete the points of $S\setminus T$ in any order. The resulting schedule
visits every member of the chain and costs at most $N+1-L(G)$.
\end{proof}
Let $h(\varnothing)=1$. For each nonempty symmetric $S$, put
\[
 h(S)=1+\max\{h(T):T\in\mathcal S(G),\ T\subsetneq S\}.
\]
Then $h(G)=L(G)$. To evaluate this recurrence it suffices to consider
a short list of subsets of each $S$.

\subsection{Generating candidates by reflection}\label{sec:projections}
Let $\ax$ consist of the lines through pairs of distinct sites of $G$
and their perpendicular bisectors. Every symmetric subset of $G$ has
a mirror in $\ax$. Indeed, a mirror either interchanges two points or
fixes all of them. In the latter case the subset is collinear. For
singletons use a line through the site, and for the empty set any line
suffices. If $N\le1$, take a single line containing $G$.

For $A\in\ax$ put
\[
                   P_A(S)=S\cap\rho_A S.
\]
This is the largest subset of $S$ invariant under reflection in $A$.
For a nonempty symmetric set $S$, form a family $\mathcal C_S$ by applying
the following rule for each $A\in\ax$.
\begin{itemize}\setlength\itemsep{1pt}
\item If $P_A(S)\ne S$, include $P_A(S)$.
\item If $P_A(S)=S$, include $S\setminus O$ for each orbit $O$ of
$\rho_A$ on $S$. Each orbit is a fixed point or an exchanged pair.
\end{itemize}
\begin{prop}\label{prop:projection}
For every nonempty symmetric $S\subseteq G$,
\[
                  h(S)=1+\max_{T\in\mathcal C_S} h(T).
\]
\end{prop}
\begin{proof}
Let $T$ be the set immediately below $S$ in a longest chain ending at
$S$. Choose a mirror $A\in\ax$ of $T$. Then $T\subseteq P_A(S)\subseteq S$.
If $P_A(S)$ is a proper subset of $S$, it must equal $T$, since otherwise
we could insert it into the chain. If $P_A(S)=S$, the difference
$S\setminus T$ is a nonempty union of orbits. Two or more orbits
would again allow an insertion. Thus $T\in\mathcal C_S$. Conversely,
every member of $\mathcal C_S$ is a proper symmetric subset of $S$.
\end{proof}
\clearpage
\head{Number of states on a grid.}
Put $N=mn\ge2$ and $b=\max(m,n)$. Each mirror contains at most $b$
grid sites. If $f$ sites are fixed and $r$ pairs are exchanged inside the
grid, then $f+2r\le N$. The number of complete orbits is therefore at most
$\lfloor\frac{N+b}{2}\rfloor$. A symmetric set is a union of complete
orbits for some mirror. As there are at most $N(N-1)$ candidate lines,
\[
 |\mathcal S(G_{m,n})|\le
 \min\left\{2^N,\ N(N-1)\,2^{\left\lfloor\frac{N+b}{2}\right\rfloor}\right\}.
\]
For each visited set, Proposition~\ref{prop:projection} generates at
most $N$ candidates per line. For a worst-case bound, store the heights
in a balanced search tree and compute each height only once.
This takes polynomial time per visited set.
All tests use grid coordinates and rational reflections with polynomial
bit length. In particular the running time on an $n\times n$ square is
bounded by a polynomial in $n$ times $2^{\frac{n^2+n}{2}}$.

\head{Computing a deletion order.}
For each nonempty $S$ store one maximizing $T$. Following these choices
from $G$ to the empty set gives a longest chain. If the best height
already found at $S$ is at least $|T|+2$, the candidate $T$ can be skipped,
since a chain ending at $T$ has at most $|T|+1$ sets. The same test
applies to a whole line if $T$ is replaced in this bound by $P_A(S)$.

\subsection{A recurrence over all subsets}\label{sec:subsets}
For comparison, let $C(S)$ be the minimum total charge of a deletion
order starting at $S$, including the charge of $S$ itself.
Conditioning on the first point removed gives
\[
 C(\varnothing)=0,\qquad
 C(S)=\chi(S)+\min_{p\in S} C(S\setminus\{p\})\quad(S\ne\varnothing).
\]
For the symmetric initial grid $G$, $C(G)=D(m,n)$. For each line
in $\ax$, mark every union of complete reflection orbits in $G$.
Section~\ref{sec:projections} shows that this marks precisely the
symmetric subsets. Once the marks are known, the recurrence uses
$N2^{N-1}$ predecessor visits and $O(2^N)$ table entries.

\subsection{Connection with linear orderings}
The minimum linear ordering problem
minimizes the sum of a set function over the nonempty prefixes of a
permutation~\cite{farhadi}. For a symmetric board $G$, reverse a deletion order. Its nonempty prefixes
are exactly the nonempty states of the deletion chain. Since
$\chi(G)=\chi(\varnothing)=0$, their aggregate cost for $\chi$ is precisely
the MASP score.

This function need not be submodular. For $A=\{(0,0),(1,0)\}$ and
$B=\{(0,0),(0,2)\}$, the union is a scalene triangle, whereas $A$, $B$
and their intersection are symmetric. Thus
\[
 \chi(A)+\chi(B)=0<1=\chi(A\cup B)+\chi(A\cap B).
\]
Consequently, guarantees requiring submodularity do not apply directly.
\clearpage
\section{Prescribed mirrors and the cost of a new axis}\label{sec:fixed}
\subsection{Mirrors prescribed by a dihedral group}
\label{sec:dihedral}
We first solve a comparison problem. Fix $q\ge2$ equally spaced lines through the origin,
with successive angles $\frac{\pi}{q}$. Let $\ax$ be this family and let $H$ be the dihedral group
of order $2q$ generated by their reflections. Count a state as free only if a line in $\ax$
witnesses it. Denote the union of these lines by $U$.
\begin{thm}\label{dihedral}
If the initial finite set $S$ is invariant under $H$, the minimum cost with prescribed
mirrors is
\[
                        \frac{|S\setminus U|}{2}.
\]
The value is unchanged by allowing preliminary relocations.
\end{thm}
\begin{proof}
Every permitted reflection preserves $U$ and has no fixed point outside $U$. In any free
state the number of points outside $U$ is therefore even. A single operation changes that
number by at most one. To reach zero from $2b$, the schedule must visit each of
$2b-1,2b-3,\ldots,1$ at least once. These visits cost at least $b$.

For equality, fix one mirror. Remove every point outside $U$ in reflected pairs, paying once
per pair. The points left on $U$ form a union of whole $H$-orbits. A nonzero such orbit is a
regular $q$-gon, with an antipodal pair when $q=2$. Order its vertices cyclically and remove
them in this order. After every deletion the remaining vertices form a consecutive arc. If
its endpoint angles are $\alpha$ and $\beta$, chosen along the arc, reflection in the line
of angle $\frac{\alpha+\beta}{2}$ reverses the arc. This line belongs to $\ax$ because the angles
differ by multiples of $\frac{2\pi}{q}$ and the first vertex lies on a mirror. Other whole orbits
remain invariant. Repeat and remove the origin last if present.
\end{proof}
\begin{center}
\begin{tikzpicture}[scale=.66]
\foreach \j in {0,1,2,3}{
 \begin{scope}[xshift=\j*5.25cm]
 \foreach \a in {0,45,90,135}\draw[black,thin,densely dotted] (\a:1.95)--(\a:-1.95);
 \pgfmathsetmacro{\ang}{(90*\j+270)/2}
 \draw[black,very thick] (\ang:2)--(\ang:-2);
 \foreach \i in {0,1,2,3}{
 \draw[black,thin] (90*\i:1.4) circle(.14);
 \ifnum\i<\j\else\fill[black] (90*\i:1.4) circle(.15);\fi}
 \end{scope}}
\end{tikzpicture}\\[-1pt]
\parbox{.94\linewidth}{\small\refstepcounter{figure}\textbf{Figure \thefigure.} A four-point
orbit on the mirrors. The solid line witnesses each successive state. The next deletion
empties the orbit.}
\end{center}
\begin{cor}
For the two midlines of a rectangle the cost is $2\left\lfloor\frac{m}{2}\right\rfloor\left\lfloor\frac{n}{2}\right\rfloor$. For
a square of side $n$ with both diagonals also allowed it is $\frac{n^2-2n}{2}$ for even $n$ and
$\frac{n^2-4n+3}{2}$ for odd $n$.
\end{cor}
Indeed, the four square mirrors cover $2n$ points for even $n$ and $4n-3$ for odd $n$. The
corollary concerns a fixed family of lines. It supplies an upper bound when all mirrors are
available.
\head{An upper bound for unrestricted deletion.}
\begin{prop}
For all $m,n\ge3$,
\[
 D(m,n)\le \left\lceil\frac{(m-1)(n-1)}{2}\right\rceil-2.
\]
\end{prop}
\begin{proof}
An outer row of length $n$ costs at most $\left\lfloor\frac{n}{2}\right\rfloor$ to remove in pairs, deleting
its central point separately if necessary. The same holds for columns. If one dimension is
odd, first reduce the other to three, then reduce the odd dimension to three. For example,
with $n$ odd this costs at most $\frac{(m-3)(n-1)}{2}+(n-3)$. If both are even, first remove one row
at cost $\frac{n}{2}$ and apply the odd case to $(m-1,n)$. In each case the $3$ by $3$ square costs
zero by Theorem~\ref{dihedral}.
\end{proof}
\subsection{The first new mirror}
\label{sec:escape}
Suppose $2\le m<n$ are both even. Call the two original midlines old. Stop at the first
state admitting any other mirror, even if an old one still works. Write $E$ and $E_D$ for
the minimum charge up to this event, with and without preliminary relocations. Any such
prefix extends to a complete schedule.
\begin{thm}\label{escape}
For even $m<n$,
\[
 E(m,n)=\left\lfloor\frac{m}{4}\right\rfloor,\qquad E_D(m,n)=\frac{m}{2}.
\]
In particular $F(m,n)\ge\left\lfloor\frac{m}{4}\right\rfloor$ and $D(m,n)\ge \frac{m}{2}$.
\end{thm}
\begin{proof}
Write $G=\G$. For a new line $L$, let $d=|G\setminus\rho_LG|$. A shifted vertical or
horizontal mirror loses at least one column or row. For every other direction the $m$
horizontal rows reflect to $m$ nonhorizontal lines, each meeting each original row at most
once. Thus $|G\cap\rho_LG|\le m^2$ in this case. In all cases $d\ge m$.

At the first new mirror let $h=|G\setminus S|$ and $a=|S\setminus G|$. Each of the $d$
points is absent or has a distinct partner outside $G$, so $m\le d\le h+a\le 2h$. For
deletions alone $a=0$, hence $h\ge m$.

Earlier, every free state had an old mirror. Both old mirrors preserve $G$ and fix no grid
point, so $h$ was even at every earlier free state. As $h$ changes by at most one, each
positive odd integer strictly below the terminal number of holes incurs a charge. The
resulting bounds are $\left\lfloor\frac{m}{4}\right\rfloor$ and $\frac{m}{2}$, respectively.

For deletion alone remove the rightmost column in pairs about the horizontal midline. The
remaining rectangle has a shifted vertical mirror. For relocations use the same new mirror
$x=\frac{n-2}{2}$. It exchanges columns $n-1$ and $-1$. We must empty both positions in some rows
and fill both in the others.

Write $m=4r+2s$, $s\in\{0,1\}$. Choose $r$ pairs of rows reflected across the horizontal
midline as sources, and $r$ other pairs as destinations. For each matched pair of pairs move
the two source points in column $n-1$ to the two destination positions in column $-1$. The
horizontal symmetry returns after the second move. If $s=1$, one reflected pair of rows
remains. Move the rightmost point of one row to column $-1$ in the other. This last step
completes the new vertical symmetry. The charge is at most $r$.
\end{proof}
\head{Example.} For $m=6$, move the two rightmost points of the outer rows to the new left
column in rows $1$ and $4$ (numbering from zero). Move the rightmost point of row $2$ to the
new column in row $3$. Three relocations suffice at cost one. The theorem concerns the first
new mirror only.
\clearpage
\section{Exact and asymptotic deletion costs}\label{sec:limits}
For a given deletion order, select a subsequence of states, called
\emph{records}, starting with the full grid. Mark an edge between
successive records if both records are symmetric. The records need
not be consecutive in the original order.

\begin{lem}\label{lem:records}
Suppose a prefix of the record sequence has $t$ edges, of which $f$
are marked. If the whole deletion order has cost $q$, then
\begin{equation}\label{eq:records}
                  2q\ge t-f+\chi(S),
\end{equation}
where $S$ is the last record of the prefix.
\end{lem}
\begin{proof}
Every unmarked edge touches a charged record. Each charged record
covers at most two edges of the prefix, and the last record covers at most one.
\end{proof}

\subsection{Two and three rows}\label{sec:thin}
\begin{thm}\label{thin}
For all $n\ge5$,
\[
           D(2,n)=D(3,n)=\left\lfloor\frac{n}{2}\right\rfloor .
\]
For positive $n<5$ the values are
\[
\begin{array}{c|rrrr}
 n&1&2&3&4\\\hline
 D(2,n)&0&0&1&2\\
 D(3,n)&0&1&0&1
\end{array}
\]
\end{thm}
\begin{proof}
Put $d=\lfloor\frac{n}{2}\rfloor$ and $\epsilon=n-2d$. With three rows,
first delete the middle row for free by horizontal symmetry. With two
rows, remove one row in pairs about the vertical midline, taking its
central point separately when present. Each pair costs at most one.
The last row is collinear, giving the upper bound $d$.

\head{What a mark forces.}
For the lower bound let $m\in\{2,3\}$ and $n>m$. Record the full
configuration initially and just after each deletion from either outer
row. The records include any surviving middle points. Between two
successive records exactly one outer point is deleted.

While both outer rows are occupied and one contains more than $m$
points, an oblique mirror is impossible. It would send the longer
row to a nonhorizontal line containing at most $m$ sites. A horizontal
mirror requires identical outer sets of abscissae.

If both ends of a marked edge have nonempty outer rows and neither
admits an oblique mirror, the outer rows have a common vertical mirror
at both ends. Indeed, two vertical mirrors agree by the unchanged row.
Both records cannot have horizontal mirrors. If one does, its two
identical outer rows inherit the vertical symmetry of the unchanged
row from the other record. The point deleted from the outer rows must
therefore be fixed by the common vertical mirror. It is the center of
an odd-sized row.
\clearpage
\head{The stopping rule.}
Stop at the first record where one outer row is empty or both outer
rows have at most $m$ points. We seek $2q\ge 2d-1$, which suffices
since $q$ is an integer.

\head{Case 1. One row empties first.}
Call that row $X$ and let $k$ points have been deleted from the other
row $Y$. There are $n+k$ edges. The rule for marks still holds on the
last edge if it is marked. Just before it the single point of $X$
must be at the center of $Y$, since $Y$ still has more than $m$ points.

Suppose $b$ of the $k$ deletions from $Y$ are marked. Cut the edge
sequence at its $k-b$ unmarked $Y$-deletions, omitting the cut edges.
Each resulting interval has at most one marked $X$-deletion.
Indeed, between two such marks, $Y$ would be unchanged or lose only
its center at marked deletions. It would remain nonempty with the
same center. The second mark on $X$ would then have to remove the same
point twice. For even $n$ the first interval has no marks, since $Y$
starts with a half-integral center and a mark requires an occupied
center. Consequently $f\le b+(k-b)+\epsilon=k+\epsilon$.
Equation~\eqref{eq:records} gives $2q\ge n-\epsilon=2d$.

\head{Case 2. Both rows become short.}
Take the prefix ending one record \emph{before} the stop. Call the rows
$X,Y$ with sizes $x,m+1$, respectively, where $1\le x\le m$.
Let $u$ count unmarked edges of this prefix that delete from an odd-sized
outer row. All sizes here are measured just before deletion. Every
deletion from an even-sized row is unmarked, so counting these in each
row separately gives
\begin{equation}\label{eq:even}
  2q\ge 2d-\left\lfloor\frac{x}{2}\right\rfloor
              -\left\lfloor\frac{m+1}{2}\right\rfloor+u+\chi(S),
\end{equation}
where $S$ ends the prefix. Indeed, a row reduced from $n$ points to $r$
contributes $d-\lfloor\frac{r}{2}\rfloor$ deletions from even sizes. Each further unmarked edge contributes
one more unit if we extend the prefix and reevaluate the last term.

\head{Two marks in one row.}
If deletions from sizes $s$ and $s-2$ in one row are both marked,
its set $E$ of abscissae just after the first is symmetric about $a$.
Removing one point from $E$ gives a set symmetric about $b\ne a$,
since $a$ has been removed and $b$ is occupied. Reflection in $b$
sends $E$ to $E+2(b-a)$ by symmetry about $a$. These two sets share
at least $|E|-1$ points. Thus at most one point lacks a predecessor
under translation by $2(b-a)$, so $E$ is one arithmetic progression.
Its overlap with the translate omits an endpoint. Hence the row just
before the second mark is also a progression.

Both outer rows reach size four or less in the prefix. For $n\ge9$,
marks from sizes $9,7,5$ cannot all occur in a given row. The first
two would make the seven sites a progression. Removing its center
leaves a gap, whereas the last two marks require the six survivors to
be a progression. For $n=7,8$, marks at sizes 7 and 5 already contradict
each other. A symmetric seven-point subset of the initial interval is
consecutive, since for $n=8$ its missing point must be an endpoint.
Thus $u\ge2$ for $n\ge7$, and \eqref{eq:even} gives $2q\ge2d-1$.
\clearpage
\head{Five and six columns.}
Continue in Case 2. A mark at size five removes the center $c$ of
five consecutive sites. For $n=6$ the only way to leave five sites
symmetric is to remove an endpoint. The four survivors have coordinates
$c\pm1,c\pm2$. No three of these form an arithmetic progression.
Thus a later deletion from size three in that row cannot be marked
within the prefix. In particular, $x=1$ implies $u\ge1$, which suffices
in \eqref{eq:even}.

For $m=2$ and $x=2$, $Y$ has reached size three. If $Y$ was marked
at five, its three remaining sites do not form a progression. The last
prefix record is then charged, since the row sizes are two and three
and no vertical mirror is possible. Otherwise $u\ge1$. Either gives
the extra unit needed in \eqref{eq:even}.

\head{Three rows with $x=2$ or $3$.}
Now \eqref{eq:even} gives $2q\ge2d-3+u+\chi(S)$. If neither size-five
deletion was marked, $u\ge2$ suffices. To treat the other possibilities,
observe that an oblique mirror forces any three sites in one row to be
consecutive. Their images meet all three rows. Two consecutive images
have vertical difference one, integer horizontal difference $v$ and
integer distance $w$, inherited from the original row. The equation
$w^2-v^2=1$ forces $w=1$ and $v=0$. Hence the mirror is diagonal and
every row has horizontal span at most two.

If $Y$ was marked at five, the next outer deletion after the prefix,
from four to three in $Y$, leaves a triple that is not a progression.
Neither end admits an oblique mirror, so the edge is unmarked by the
even size of $Y$. If the new record is charged, this edge and the last
term of \eqref{eq:records} supply two units. If it is free, the outer
rows must be identical copies of this triple. The next outer deletion
leaves one such triple and a pair, forcing a charge. We have again
found two additional unmarked edges.

Otherwise $X$ was marked at five and $u\ge1$. A charged prefix endpoint
suffices, and is forced if $x=3$. If $x=2$ and $S$ is free, $X$ and $Y$
have a common vertical mirror. Both lie in $[c-2,c+2]$, since at the
mark on $X$ the other row was also symmetric about $c$ within the original
interval. If the next edge were marked, the new record would need an
oblique mirror, as $Y$ had even size. Thus $Y$ would leave three
consecutive points and $X$ would have span at most two. A symmetric
four-point row containing three consecutive integers consists of four
consecutive integers. Indeed, two of the three must be paired,
and the center cannot be the middle site of the triple. The center
of $Y$ is therefore $c\pm\frac{1}{2}$. The two sites of $X$
must therefore be one unit apart and include $c$, which was deleted.
Thus the next edge is unmarked, as required.

\head{Smaller boards.}
One row or column costs zero. The $2\times2$ and $3\times3$ squares cost
zero by Theorem~\ref{dihedral}. On $3\times4$ the first outer deletion
breaks symmetry. The untouched row of four forces a vertical mirror
between columns, while the shortened row has odd size. A whole column
can be removed at cost one by taking the middle point first and then
the outer pair, leaving a $3\times3$ square.

For $2\times3$ and $2\times4$, Cases 1 and 2 apply. By \eqref{eq:even}
only $x=2$ with a mark at size three on $X$ needs attention. At this
mark both rows have the same integral center. Since $n\le4$ and
$|Y|\ge3$, both must be the same consecutive triple before deletion. The two
survivors in $X$ are two units apart, excluding oblique mirrors while
both remain. Their images would have horizontal separation $\sqrt3$.
Deleting from $X$ leaves its lone site off the center of $Y$. Thus only
removing the middle of $Y$ can preserve symmetry next. This leaves a
rectangle of side lengths two and one whose next deletion gives a
scalene triangle. The prefix already costs at least $d-1$ by \eqref{eq:even}.
The further charge gives the required $d$.
\end{proof}
\clearpage

\subsection{Three-term progressions in time order}
For the square grid we will apply Lemma~\ref{lem:records} to the full
deletion order. To control its marked edges, we first study the projections
of deleted sites onto a line. The values $1,3,5$ in this order
would violate the condition below, whereas $3,1,5$ would not.
\begin{lem}\label{order}
Fix $C>0$. A sequence of distinct integers $z_1,\ldots,z_m$ with
$\sum_{i<m}|z_{i+1}-z_i|\le Cn$ and no triple $i<j<k$ with
$z_i+z_k=2z_j$ has $m=o(n)$, uniformly over such sequences.
\end{lem}
\begin{proof}
Suppose $m\ge\eta n$ along a subsequence with $n\to\infty$, where
$\eta>0$. Translate to $z_1=0$. Put $t_1=0$ and
$t_{i+1}=t_i+\frac{|z_{i+1}-z_i|}{n}$. On $[0,C]$ interpolate the data
\[
                f_n(t_i)=\frac{z_i}{n},\qquad g_n(t_i)=\frac{i-1}{n}
\]
linearly, extending constantly after $t_m$. Both functions are
$1$-Lipschitz because the integer steps have magnitude at least one.
Pass to uniform limits $f,g$ along a common subsequence by
Arzel\'a--Ascoli. Since $g(C)-g(0)\ge\eta$, absolute continuity
and almost-everywhere differentiability give an interior point $t$
where both derivatives exist and $g'(t)=\gamma>0$.

For all sufficiently small fixed $r>0$ and then all sufficiently large $n$,
the interval $I=[t-r,t+r]$ contains at least $\gamma rn$ sample times,
by uniform convergence of $g_n$ and the fact that its sample increments
are $\frac{1}{n}$. The corresponding integers lie in an interval of
$N=\lceil 2rn\rceil+2$ consecutive integers, since $f_n$ is $1$-Lipschitz.
Their density is at least $\frac{\gamma}{3}$ for large $n$. By Varnavides'
theorem~\cite{var}, there are at least $cN^2$ increasing three-term
progressions, with $c>0$ depending only on $\gamma$. At most
$N\left\lfloor\frac{cN}{2}\right\rfloor$ have common difference at most $\frac{cN}{2}$.
We can therefore find a progression with difference greater than
$\frac{cN}{2}\ge crn$. The constant $c$ is independent of $r$.
Choose $r$ small enough and then $n$ large enough that the preceding
estimates hold and that throughout $I$
\[
     |f_n(u)-f(t)-f'(t)(u-t)|<\frac{cr}{4}.
\]
This uses differentiability of $f$ and uniform convergence. The three
sample values of $f_n$ differ pairwise by more than $cr$. Their order
therefore agrees with that of the affine approximation. Its slope
cannot be zero. Thus the three integers occur in increasing or decreasing
order in time, giving the forbidden triple.
\end{proof}

\subsection{Square grids}
On a square the two mirrors before and after a deletion can meet at
an angle. We will find a line through the deleted point that controls
membership on its normal, even when the original two mirrors differ.
\begin{thm}\label{square}
For square grids,
\[
      \lim_{n\to\infty}\frac{D(n,n)}{n^2}=\frac{1}{2}.
\]
\end{thm}
\begin{proof}
In an arbitrary deletion order call a deletion marked if both the state
immediately before and the state immediately after it are symmetric.
We prove that the number of marked deletions is $o(n^2)$ uniformly.
Fix $0<\varepsilon<1$ and first retain only marked deletions whose
pre-deletion set $S$ has at least $\varepsilon n^2$ points.

\clearpage
\head{A line through the deleted point.}
Write $p$ for that point, $A$ for a mirror of $S$ and $B$ for one of
$S\setminus\{p\}$. If $A=B$, take $L=A$ as it fixes $p$.
Distinct parallel mirrors are impossible for large $n$. Outside the
common normal through $p$ the two sets agree and are invariant under
both reflections, hence under a nonzero translation. This would leave
at most $n$ points, all on the normal.

If $A$ and $B$ are distinct and intersect, put $O=A\cap B$ and let $K$
be the group generated by the two reflections. On the orbit $Kp$ the two counts $|S\cap Kp|$ and
$|(S\setminus\{p\})\cap Kp|$ differ by one. If neither generator fixed a point of the orbit, both counts
would be even. Hence for some $k\in K$, $kp$ is fixed by one generator.
The conjugate $k^{-1}\rho k$ of that generator $\rho$ has a mirror $L$ containing
$p$ and $O$. No assumption on the order of $K$ is needed.
Outside the circle $\Gamma$ about $O$ through $p$ the two sets agree
and are invariant under $K$. This includes the case $\Gamma=\{O\}$.
Thus $S\setminus\Gamma$ has mirror $L$. On the normal to $L$ through $p$,
points $p+v$ and $p-v$ for nonzero $v\perp L$ lie strictly outside
$\Gamma$, since their squared radii are $|p-O|^2+|v|^2$.
They have identical membership in $S$. In the case $A=B$ take
$\Gamma=\varnothing$, and the same membership statement holds.

\head{Finitely many directions.}
A circle meets the grid in at most $2n$ points by counting rows.
For large $n$, $S\setminus\Gamma$ has at least $\frac{\varepsilon n^2}{2}$
points. Two of them are at bounded distance depending only on
$\varepsilon$, by partitioning the grid into square blocks of a
sufficiently large fixed side. Their nonzero integer difference vector
is sent by the linear part of the reflection to another integer vector
of equal length. There are finitely many such pairs, and each pair
determines at most one linear reflection. Its normal is rational in
direction, given by the difference of the vectors if they differ, or
perpendicular to the vector if they agree. Choose a primitive integer
normal $w$ for each possible direction.

\head{Bounded variation on each normal line.}
The centroid $b(S)$ is within $O_\varepsilon(1)$ of $L$. Indeed the
centroid of $S\setminus\Gamma$ lies on $L$, and the omitted fraction
is at most $\frac{2}{\varepsilon n}$ in a square of diameter less than $2n$.
Each deletion in the dense part of the order changes the centroid by
$O_\varepsilon\!\left(\frac{1}{n}\right)$. Its total path length there is $O_\varepsilon(n)$.

Fix $w$ and a line parallel to $w$ containing grid points. In time order,
list the retained points $p_i$ on it assigned normal $w$, and set
$z_i=w\cdot p_i$. These distinct integers differ from the corresponding
$w\cdot b(S_i)$ by $O_\varepsilon(1)$, as $p_i\in L_i$.
Here $S_i$ and $L_i$ refer to the set and line at the deletion of $p_i$.
There are at most $n$ points on the line, so these bounded errors
add $O_\varepsilon(n)$ to the total variation, which is still $O_\varepsilon(n)$. A triple as in Lemma~\ref{order} would give
$p_i+p_k=2p_j$. Just before the deletion of $p_j$, $p_i$ is absent and $p_k$
present, contradicting the membership statement at $p_j$.
There are therefore $o_\varepsilon(n)$ retained points per line.
There are $O_\varepsilon(n)$ lines per direction, by the integer values
of $(-w_2,w_1)\cdot p$. Summing gives $o_\varepsilon(n^2)$.
The discarded tail adds at most $\varepsilon n^2$ marks. Letting
$\varepsilon$ tend to zero proves the claim.

Applying Lemma~\ref{lem:records} to all $n^2$ edges gives $2D(n,n)\ge n^2-o(n^2)$. A fixed mirror gives the
matching upper bound $\left\lfloor\frac{n^2}{2}\right\rfloor$.
\end{proof}
\clearpage
\section{Preliminary moves on fixed-width grids}\label{sec:wide}
\subsection{A free schedule for two rows}\label{sec:tworows}
\begin{thm}\label{thm:two}
For every $n\ge1$, $F(2,n)=0$. Consequently
for $n\ge 3$ the saving is exactly
\[
        D(2,n)-F(2,n)=\left\lfloor\frac{n}{2}\right\rfloor .
\]
\end{thm}
\begin{proof}
For $k=0,\ldots,n-1$ move $(k,1)$ to $(n+k,0)$. After $k$ moves the two
rows occupy the integer intervals
\[
 y=1:\ [k,n-1],\qquad y=0:\ [0,n+k-1].
\]
For $0\le k<n$ both have midpoint $\frac{n+k-1}{2}$, so the vertical line through
that abscissa is a mirror. After $n$ moves all points lie on $y=0$.
Every subsequent deletion preserves the horizontal mirror $y=0$. This proves $F(2,n)=0$.
The saving follows from Theorem~\ref{thin}.
\end{proof}
\begin{center}
\begin{tikzpicture}[x=.36cm,y=.54cm]
\foreach \k [count=\i from 0] in {0,1,3,6}{
  \begin{scope}[xshift=\i*3.74cm]
    \draw[black,dashed] ({(5+\k)/2},-.55)--({(5+\k)/2},1.55);
    \foreach \j in {0,...,11}{
      \ifnum\j<\numexpr6+\k\relax \fill[black] (\j,0) circle(2.2pt);\fi
      \ifnum\j<6 \ifnum\j<\k\else \fill[black] (\j,1) circle(2.2pt);\fi\fi}
    \node[font=\small] at (4.5,-1.1) {$k=\k$};
  \end{scope}}
\end{tikzpicture}\\
\parbox{.95\linewidth}{\small\refstepcounter{figure}\textbf{Figure \thefigure.}
Four stages for $n=6$. The vertical mirror shifts half a unit to the right at each move. The final row is also its own horizontal mirror.}
\end{center}

\subsection{Three rows with a bounded number of moves}
\begin{prop}\label{three}
On $G_{3,n}$, any schedule with $t$ preliminary relocations
and $b$ charged deletions satisfies
\[
            b\ge\left\lfloor\frac{\max(0,n-2t-4)}{4}\right\rfloor.
\]
\end{prop}
\begin{proof}
After $t$ relocations each original outer row contains at least
$n-t$ points and at most $t$ points lie outside the three original
lines. Follow the first $n-2t-4$ deletions from the two outer lines,
recording each resulting state (there is nothing to prove if this
number is nonpositive). Both lines still have at least $t+4$ points.
An oblique reflection sends one such row to a line containing at most
three points on the original lines and at most $t$ others.
A shifted horizontal reflection sends at least one outer row outside
all three lines. Thus only vertical mirrors and the middle row $H$ are possible.

Choose a mirror at each record in a run of free records. All chosen
vertical mirrors coincide. Indeed, between adjacent records just one
outer row changes, so an unchanged nonempty row determines the common
center if both witnesses are vertical. In a block of $H$-records
the outer rows have identical abscissae, so two such records cannot
be adjacent. At a single intervening $H$-record one unchanged copy
on each side determines the same center. Other deletions between
records do not affect this reasoning.

Thus the run uses only $H$ and one vertical line $V$ (choose any $V$
if none occurs). The number of outer-row points off $V$ is even at
each record and changes by at most one between records. All intervening
outer deletions must lie on $V$, which contains at most two outer
points. Each run therefore has length at most three. Every four
consecutive records include a charge. This gives the stated bound.
\end{proof}
This estimate loses its force when $t$ is large. To treat an arbitrary
number of moves we control each entire run of free states.

\clearpage
\subsection{A common bound for runs of free states}\label{sec:runs}
For $m\ge3$ put $h_0=\frac{m-1}{2}$ and write
$H=\{y=h_0\}$, $V_a=\{x=a\}$. A row is a whole horizontal line.
For $d>0$ let $P_d$ count all points on the pair of rows $y=h_0\pm d$.
There are $p=\left\lfloor\frac{m}{2}\right\rfloor$ original pairs.
An original noncentral row is any member of one of them.

\begin{lem}\label{run}
Consider consecutive free states with chosen witnesses $H$ or $V_a$,
allowing $a$ to vary. Suppose every original noncentral row has at
least six points throughout, and at least three rows are occupied
during relocations. The following bounds hold for the absolute changes over this run.
\[
\begin{array}{lcc}
\toprule
 & \text{Each }P_d &\text{Each original noncentral row}\\
\midrule
m=3 &6&7\\
m\ge4 &4&6\\
\bottomrule
\end{array}
\]
\end{lem}
\begin{proof}
Adjacent vertical witnesses agree. A relocation leaves at least one
occupied row untouched, as does a deletion. A nonempty finite row has
at most one vertical mirror. Within a block of vertical witnesses all
changes are on this common line. Indeed, each set difference is invariant
under the common reflection and has size at most one. The same argument
applies to a block of $H$-witnesses.

\head{A fixed vertical line.}
On a portion using only $H$ and $V_c$, for every $d,s>0$ the count on
$y=h_0\pm d$ at $|x-c|=s$ is even under either witness. It changes by
at most one in a step, so it is constant. Consequently $P_d$ varies by
at most two, the number of sites at $x=c$ in this row pair.

\head{Switches.}
Read the vertical witnesses in order, omitting $H$. Between successive
distinct entries $V_a,V_b$ there is a nonempty block of $H$-states.
Choose one representative of this block and call it a switch.
All its off-$H$ points are constant throughout the block. In each
occupied pair of rows they form two copies of a finite nonempty set $X$
of abscissae. Write $\delta_a(X)=|X\setminus(2a-X)|$.

Passing between the block and the bordering $V_a$-state requires at least
$\delta_a(X)$ site edits in each copy. Each unmatched point must be
removed or its missing partner supplied. A step has at most two site edits.
Thus, counting each occupied pair separately,
\[
             \sum_X\delta_a(X)\le1,\qquad \sum_X\delta_b(X)\le1.
\]
Every $X$ contributes at least one to the combined sums, since it cannot
have two centers. At a switch there are at most two occupied row pairs.
If there are two, one has defects $(0,1)$ and the other $(1,0)$.
Whenever the defects are $(0,1)$ or $(1,0)$, $X$ is an arithmetic
progression of step $e=2|a-b|$. Indeed reflection in the other center
translates the symmetric set by $\pm e$, leaving just one point without
a predecessor in that direction.

\head{Two successive switches.}
Between them all chosen witnesses are $H$ or a common $V_c$.
For each pair of rows, the multiset of positive distances from $c$ in
one copy $X$ is the same at both switches, by the even-count invariant.
In particular $\delta_c(X)$ is unchanged, counting an absent pair as
empty. It is the number of positive distances of multiplicity one.
\head{Reading the population from distances.}
Suppose an original row pair at a switch has defects $(0,1)$ or
$(1,0)$. Its progression has midpoint $c$ or $c\pm\frac{e}{2}$, where
$e$ is local to the switch. Its distinct positive distances from $c$
start at $\frac{e}{2}$ or $e$ and advance by $e$. There are at least two
such distances since the length is at least six. They determine $e$
and whether zero occurs, since zero occurs exactly when the least
positive distance is $e$. Thus if the pair has either of these defect
patterns at both successive switches, its populations there agree.

\head{Two or more original pairs.}
For $p\ge3$ no switch is possible. For $p=2$ both occupied pairs at any
switch must be the original ones. The preceding distance argument
applies to both, and all other pairs are empty at every switch.
Hence every $P_d$ has the same value at all switches.

\head{One original pair.}
Now $m=3$. A single occupied pair can have defects $(1,1)$, so the
progression argument alone does not suffice. Consider two successive
switches with common vertical witness $V_c$. If every defect at $c$
vanishes, there is only the original pair at each switch, and the
distance argument gives equal populations. Thus the total population
off $H$ agrees in this case.

If some defect at $c$ is one, it stays one at every intervening $H$-state.
Each passage between $H$ and $V_c$ therefore uses both edits off $H$.
In particular both ends of every intervening vertical block are joined
to $H$-states by relocations. All operations inside that block are then
relocations, by the order of the phases. They can alter the population
of $H$ only at $H\cap V_c$, hence by at most one in total. The off-$H$
counts at the two bordering $H$-states are even, so they agree. Steps
between $H$-states also preserve the off-$H$ count. This proves that the off-$H$ count agrees at all switches.

If both switches have two occupied pairs, the original pair has equal
populations there by the distance argument. We now compare all switches.
If switches of both types occur, each maximal consecutive list of
two-pair switches borders a one-pair switch on at least one side.
At that boundary the additional pair has no positive distance from the
common $c$, so it has exactly two points. Its total stays two throughout
the list, by constancy of both the full off-$H$ count and the original
pair count there. If all switches have two pairs, the additional population
is also constant. Its row pair can change identity only when the previous
pair has no positive distance, in which case its population is two.
If all switches have one pair the conclusion is immediate.
Thus any two switches differ by at most two in every $P_d$.
\head{Endpoints of the run.}
Before the first and after the last switch, every $P_d$ changes by at
most two in each portion. With no switch the whole run changes it by at
most two. Thus the bound is $K=6$ for $m=3$ and $K=4$ for $m\ge4$.
For a single original noncentral row compare the first and last
$H$-states. Their counts in that row differ by at most $\frac{K}{2}$
by the pair bound on this subrun. Each endpoint differs from its
nearest $H$-state by at most two, allowing one bordering step and
a vertical block. Without $H$ the bound is one. This proves the
single-row bound $2+\frac{K}{2}+2$.
\end{proof}
\subsection{Three rows with unrestricted preliminary moves}\label{sec:three}
\begin{thm}\label{strip}
For $n\ge40$ one has
\[
       \frac{n}{32}\le F(3,n)\le D(3,n)=\left\lfloor\frac{n}{2}\right\rfloor .
\]
In particular $F(3,n)=\Theta(n)$.
\end{thm}
\begin{proof}
The equality follows from Theorem~\ref{thin}.
Here $H$ is the middle row and $P_1$ counts the two original outer rows.
Suppose
the total cost is $q<\frac{n}{32}$. Stop at the first state where one of the
following holds.
\begin{itemize}\setlength\itemsep{0pt}
\item An original outer row has at most $\frac{n}{2}$ points, or $|P_1-2n|\ge \frac{n}{2}-2$.
\item Some $P_d$ with $d\ne1$ is at least $\frac{n}{2}$.
\item A mirror other than $H$ or a vertical line is present.
\end{itemize}
Before the stop the original outer rows together have fewer than $3n$
points, so a relocation state has at least three occupied rows. Lemma~\ref{run} applies to every free run. There are at most $q+1$ such runs and
at most $2q$ edges incident to charged states. Allowing one final edge,
every individual outer count deviates from $n$ by at most $9q+8$,
and each pair count from its initial value by at most $8q+7$.

For $n\ge40$ we have $9q+8<\frac{n}{2}$ and $8q+7<\frac{n}{2}-2$.
A shifted horizontal mirror would send an extreme original row beyond
the original strip, where its entire pair has fewer than $\frac{n}{2}$ points.
An oblique mirror sends the two original outer rows to two nonhorizontal
lines. These meet the original two rows in at most four sites altogether.
The union of the outer points and their images would have at least
$2P_1-4>3n$ points. Thus none of the stopping conditions can occur,
whereas the empty set forces a stop.
\end{proof}

\noindent
The same argument applies to any finite prefix with fewer than $\frac{n}{32}$
charges. In particular the row and mirror restrictions hold on every
free relocation path from $G_{3,n}$.
\subsection{At least four rows}
\begin{thm}\label{wide}
For $m\ge4$ and $n\ge 8m+32$,
\[
             \frac{n}{32}\le F(m,n)\le D(m,n)\le \frac{mn}{2} .
\]
In particular $F(m,n)=\Theta(n)$ for every fixed $m\ge4$, with no
parity restriction on either dimension.
\end{thm}
\begin{proof}
The upper bound follows by deleting pairs about a fixed mirror.
We have $p=\left\lfloor\frac{m}{2}\right\rfloor\ge2$.
Stop at the first state where some original noncentral row has fewer
than six points or a mirror other than $H$ or a vertical line occurs.
The empty state guarantees a stop. Suppose the entire cost is $q<\frac{n}{32}$.
Before the stop Lemma~\ref{run} applies, since all $2p$ original noncentral rows are occupied. There are at most $q+1$ runs of symmetric states and
at most $2q$ edges incident to charged states. Including the last edge,
the deviation of every pair population from its initial value is at most
\[
                     B=4(q+1)+2q+1=6q+5.
\]
The corresponding single-row bound in Lemma~\ref{run} is six per
run. Every original noncentral row therefore has at least
$n-6(q+1)-2q-1=n-8q-7$ points at the stop.
This exceeds both six and $B$. A shifted horizontal reflection sends
an extreme original row outside the original strip, where even the
whole corresponding pair has at most $B$ points. An oblique reflection
sends the $2p$ original noncentral rows to distinct nonhorizontal lines.
Each meets the $2p$ original noncentral rows in at most $2p$ points.
The images therefore require at least $2p(n-8q-7-2p)$ points outside
those rows. At most $mn-2p(n-8q-7)$ are available. These bounds are
incompatible since
\[
  4p(n-8q-7)-4p^2-mn
  >(3p-m)n-28p-4p^2\ge0 .
\]
Indeed $3p-m\ge p-1$ and $n\ge16p+32$, giving the lower bound
$12p^2-12p-32$ on the right. This is positive for $p\ge3$.
For $p=2$ direct substitution of $m=4,5$ gives a nonnegative bound.
No stopping condition can hold, a contradiction.
\end{proof}
\begin{cor}\label{widththreshold}
For every fixed $m\ge3$, $F(m,n)=\Theta(n)$ as $n\to\infty$.
For $m=2$ the value is zero for all $n$.
\end{cor}
\begin{proof}
Combine Theorems~\ref{thm:two}, \ref{strip} and~\ref{wide}.
\end{proof}
\clearpage
\section{Symmetry-preserving reconfiguration}\label{sec:graph}
Let $\mathcal G_k$ have as vertices all symmetric $k$-point subsets
of $\R^2$. Join two distinct vertices when each has just one point
outside the other. A path is precisely a sequence of free relocations
from a symmetric board. Let $Z_k$ consist of the vertices admitting
a free deletion order. We keep translated configurations distinct.
Graph distance counts relocations, all of which are free along a path.
\subsection{Isolated vertices and infinite diameter}
\begin{prop}
For each $s\ge4$, the graph $\mathcal G_{2s}$ has isolated vertices.
\end{prop}
\begin{proof}
Take $S=\{(3^i,\pm1):0\le i<s\}$. A neighbor with mirror $L$
requires $|S\cap\rho_L S|\ge2s-2$, since at most one point and
its image are lost. A horizontal line other than $y=0$ gives at
most $s$ matches. A vertical line gives at most four by uniqueness
of the unordered representation $3^i+3^j$ in base three, allowing
$i=j$. An oblique line gives at most four by the two-row intersection
bound. For $s\ge4$ this leaves only $y=0$, which contains no point
to move. 
\end{proof}
\begin{thm}\label{diam}
For every $n\ge40$ the component of $G_{3,n}$ in $\mathcal G_{3n}$ has
infinite diameter, even when both endpoints are required to be integral.
\end{thm}
\begin{proof}
Put $G=G_{3,n}$ and $H=\{y=1\}$. We first reach $G+(1,0)$ for free. While keeping $H$,
place the $n$ middle points in a set symmetric about $x=\frac{n}{2}$.
For example, use $\{0,\ldots,n\}\setminus\{\frac{n}{2}\}$ if $n$ is even.
If $n$ is odd, the center $\frac{n}{2}$ is not integral, so instead use
$(\{0,\ldots,n\}\setminus\{0,n\})\cup\{\frac{n}{2}\}$, allowing a half-integral
intermediate point. Move $(0,2)$ to $(n,0)$. The outer intervals are
now $[1,n-1]$ and $[0,n]$ on the integer lattice, both centered at
$\frac{n}{2}$. Move $(0,0)$ to $(n,2)$, restoring $H$, and slide the middle
row to its translated position. Any prescribed change on $H$ is realized
by moving surplus sites to missing sites one at a time. Translation
and repetition reach $G+(j,0)$ for every integer $j\ge0$.

On any free path from $G$, let $R$ be the maximum of $|x|$ over the
original outer rows. These remain populated by Section~\ref{sec:three}. If a move
lands on an outer row and the new witness is $H$, its partner is an old
point. If the new witness is $V_a$, the destination row still has at
least three unchanged points. More precisely, at most one new point
and its partner need be discarded to leave a nonempty $V_a$-symmetric
set of old points. Hence $|a|\le R$ before the move, and the new point
is fixed or has an old partner. In all cases $R_{\rm new}\le3R$.
No other witness is possible. Consequently
\[
  \operatorname{dist}_{\mathcal G_{3n}}(G,G+(j,0))
        \ge \log_3\!\left(1+\frac{j}{n-1}\right).
\]
This diverges with $j$ for fixed $n$.
\end{proof}
\clearpage
\subsection{Points that survive every free continuation}\label{sec:protected}
A site may have to stay occupied even when the mirror changes.
Fix a bound $N$ on the size of the configurations. Call a nonempty
set $U$ of at most $N$ points \emph{protected} if, for every symmetric
$X\supseteq U$ with $|X|\le N$, every free relocation or deletion from
$X$ leaves all of $U$ occupied. For symmetric $X$ of size at most $N$ put
\[
 K_N(X)=\bigcup\{U\subseteq X: U\text{ is protected}\}.
\]
The union is empty if no such $U$ exists. Protection refers to occupied
positions, regardless of the identities of the points.

\begin{prop}\label{prop:invariant}
If a free relocation or deletion takes a symmetric $X$ to $Y$, then
$K_N(X)=K_N(Y)$ for any fixed $N\ge |X|$. In particular, if $K_N(X)$
is nonempty, no sequence of free moves and deletions can empty $X$.
\end{prop}
\begin{proof}
Every protected subset of $X$ survives in $Y$, so $K_N(X)\subseteq K_N(Y)$.
A free relocation between symmetric sets can be reversed. For a deletion,
$Y\subseteq X$ gives the reverse inclusion directly. The last assertion
follows from $K_N(\varnothing)=\varnothing$.
\end{proof}

\head{A sufficient test.}
For a line $B$, the smallest $B$-symmetric superset of $V$ is
$C_B(V)=V\cup\rho_B V$. This complements the intersection used in
Section~\ref{sec:projections}. If a free step removes $p\in U$ and the
result has mirror $B$, it must contain $P=C_B(U\setminus\{p\})$. Hence
\[
                     p\notin P,\qquad |P|\le N.
\]
If no pair $(p,B)$ meets these conditions, $U$ is protected. Finding
such a pair alone does not establish that a free step exists.

\head{A protected set of twenty sites.}
Take $N=24$ and
\[
             U=G_{4,6}\setminus\bigl(\{1,4\}\times\{1,2\}\bigr).
\]
The 19 surviving sites and their images would have to fit into 24
positions, so $|U\cap\rho_B U|\ge 2\cdot19-24=14$.
The two midlines $x=\frac{5}{2}$ and $y=\frac{3}{2}$ exchange all sites of $U$
in pairs. Either one forces the missing $p$ back into $P$.

For other horizontal and vertical lines the overlap is at most 12,
by counting matches within each column or row. For $x+y=j$ with
$j=0,\ldots,8$, the counts in order are $1,2,6,13,8,13,6,2,1$.
All other offsets in this direction give zero matches, and the other
diagonal direction follows by reflection.

For any remaining direction, two matches determine a primitive integer
normal $(a,b)$ with $ab\ne0$ and $|a|\ne|b|$. Indeed, an exchanged pair or two fixed sites determine the line.
Two matches in one column,
separated by $d\in\{1,2,3\}$, would have reflected difference with
vertical coordinate $\pm d(1-\frac{2b^2}{a^2+b^2})$. Integrality and
coprimality imply $a^2+b^2\mid 2d$. The only possible sum of two distinct
positive squares at most six is five, which divides none of $2,4,6$.
Thus at most six sites match, one per column. This proves protection.
Every symmetric board of at most 24 points containing this $U$ therefore
retains all twenty sites throughout any free continuation.
\clearpage
\subsection{A decision procedure with a move bound}
Infinite diameter rules out a bound depending only on $k$ for distances
between arbitrary connected vertices. For a given cost budget, it suffices to reach
some board whose minimum deletion cost is at most the unspent budget.
The following result isolates the issue of bounding the relocation count.
\begin{prop}\label{bounded}
Given $m,n,t,q$, existence of a schedule with at most $t$ relocations
and cost at most $q$ is decidable over the whole real plane. Moreover
every grid has an optimal schedule using only real algebraic coordinates.
\end{prop}
\begin{proof}
Label the points and enumerate the finite choices of move count,
moved labels, deletion order and at most $q$ steps exempt from symmetry
checks. Introduce two real variables per destination, excluding every
occupied position before the move by strict squared-distance inequalities.
At each nonexempt step choose a permutation $\pi$ of the surviving
labels and introduce a unit normal $u$ and offset $c$. Impose
\[
 u\cdot u=1,\qquad p_{\pi(i)}=p_i-2(u\cdot p_i-c)u
\]
for all surviving labels. The finite disjunction is an existential
formula over the rationals. Quantifier elimination for real closed
fields~\cite{tarski} decides it and gives the same truth value over
the real algebraic numbers. Apply this to the finite length and cost
of an optimal schedule for the last assertion.
\end{proof}
Thus a computable uniform bound on the necessary relocation count
would give a decision algorithm for the unrestricted problem.
Conversely, given an algorithm for $F$, test successive bounds with
$q=F(m,n)$ until the first success. This equivalence supplies no
numerical cutoff for $G_{4,6}$.

\head{A bound on distance from the grid.}
A computable upper bound on the relocation count of an optimal
schedule would also yield a computable upper bound on how far its
destinations need to lie from the grid. First determine the optimum
by the bounded tests. Then test successively larger integer radii
$R$, imposing for each destination $z$ the finite disjunction
\[
               \bigvee_{g\in G_{m,n}}\|z-g\|^2\le R^2 .
\]
Some radius succeeds since a finite optimal schedule exists within
the assumed move bound. A radius bound alone leaves infinitely many
possible sites in the plane.

\head{Connection to the tea bottles.}
For a schedule on $G_{4,6}$ with no charged deletions and a symmetric relocation
endpoint, the endpoint must belong to $Z_{24}$. If the budget has
already been spent at a symmetric configuration, every subsequent
relocation must follow an edge of $\mathcal G_{24}$. The next section
shows why this case is necessary for a total cost of two.
\clearpage

\section{The tea bottle problem on twenty-four sites}\label{sec:schedule}
\subsection{A longest chain on the tea bottle grid}\label{sec:exact}
We first determine the deletion cost from the inclusion order on symmetric
subsets. This calculation uses only the original grid. The freedom to
move points anywhere in the plane enters in Section~\ref{sec:sixmoves}.

\begin{thm}[Computer-assisted]\label{tea}
The minimum deletion cost on the tea bottle grid is $D(4,6)=5$.
\end{thm}
\begin{proof}
Write $G=G_{4,6}$. In any deletion order the symmetric states form a
chain in $\mathcal S(G)$. We compute the maximum possible length of
such a chain, counting both $G$ and $\varnothing$.

The lines through pairs of sites and their perpendicular bisectors give
236 distinct candidate mirrors. For each line we form all unions of
reflection orbits contained in $G$. By Section~\ref{sec:projections} this
enumeration is exhaustive. Removing duplicates leaves $31{,}138$
symmetric subsets.

Process these subsets in order of nondecreasing size. The empty set has
height one. For each subsequent set $S$, find the largest height of a
previously processed subset of $S$ and add one. This is exactly the
recurrence in Section~\ref{sec:chains}. The calculation in
Appendix~\ref{sec:chaincode} gives $h(G)=20$. Proposition~\ref{prop:chains}
now yields
\[
       D(4,6)=|G|+1-L(G)=25-20=5. \qedhere
\]
\end{proof}
\tikzset{
  deletion site/.style={
    circle,draw=black,fill=white,inner sep=0pt,
    minimum size=16pt,font=\sffamily\small
  },
  charged site/.style={
    deletion site,very thick,double,
    font=\sffamily\bfseries\small
  }
}
\begin{center}
\begin{tikzpicture}[x=.86cm,y=.86cm]
\draw[black,rounded corners=3pt,densely dotted]
  (.56,1.56) rectangle (6.44,5.44);

\foreach \x/\y/\i in {
  1/5/11,2/5/15,4/5/9,5/5/2,6/5/4,
  1/4/19,2/4/22,3/4/16,4/4/13,5/4/6,6/4/8,
  1/3/24,2/3/18,3/3/21,4/3/14,
  1/2/20,2/2/23,3/2/17,4/2/10}
  {\node[deletion site] at (\x,\y){\i};}

\foreach \x/\y/\i in {
  5/2/1,6/2/3,5/3/5,6/3/7,3/5/12}
  {\node[charged site] at (\x,\y){\i};}

\node[anchor=west,text width=6.2cm,align=left]
  at (7.25,3.5){
  \small\refstepcounter{figure}\label{fig:deletionorder}
  \textbf{Figure \thefigure.}
  An optimal deletion order without relocations.
  Double circles mark the five charged steps,
  \textbf{1, 3, 5, 7, and 12}.\\[8pt]
  The first eight deletions remove the two rightmost
  columns, leaving a $4\times4$ square.
};
\end{tikzpicture}
\end{center}

\head{Further deletion costs.} Table~\ref{tab:costs} gives the costs computed by
\texttt{mirror\_dp.cpp} using Proposition~\ref{prop:projection}.
The implementation uses a hash table and the pruning rule of
Section~\ref{sec:projections}. Its \texttt{memoized\_sets} column counts
only sets whose heights it stores. Appendix~\ref{sec:chaincode} enumerates
all symmetric subsets of $G_{4,6}$ and checks the order in
Figure~\ref{fig:deletionorder}.

\begin{center}
\begin{tabular}{c@{\qquad}*{5}{c}}
\toprule
$m\backslash n$&4&5&6&7&8\\\midrule
4&1&3&\textbf{5}&6&8\\
5&&2&4&&\\
6&&&5&&\\\bottomrule
\end{tabular}\\[5pt]
{\small\refstepcounter{table}\label{tab:costs}\textbf{Table \thetable.}
Selected deletion costs $D(m,n)$. Blank cells are omitted cases.}
\end{center}

\head{The role of the permitted mirrors.}
By Theorem~\ref{dihedral}, restricting the $4\times4$ square to its four
original mirrors gives cost four. Allowing the mirror to change to any line in the plane
reduces the cost to one, as Table~\ref{tab:costs} shows.
\clearpage
\subsection{A schedule of cost three}\label{sec:sixmoves}
Translate the grid to $1\le x\le6$ and $2\le y\le5$. In the first phase perform the
following relocations from left to right.
\begin{center}
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
Step &1&2&3&4&5&6\\\midrule
From&$(1,2)$&$(6,2)$&$(3,2)$&$(1,4)$&$(6,3)$&$(6,5)$\\
To&$(2,6)$&$(5,6)$&$(4,6)$&$(0,4)$&$(3,1)$&$(3,7)$\\
Mirror&\textbf{none}&$x=\frac{7}{2}$&$y=4$&$y=4$&\textbf{none}&$y=4$\\
\bottomrule
\end{tabular}
\end{center}
The third move switches to a horizontal mirror. The fourth move slides a point along this
mirror. The final two moves create a pair of tips above and below the board. Delete the
points in the order shown below.
\begin{center}
\begin{tikzpicture}[x=.86cm,y=.86cm]
\draw[black,rounded corners=3pt,densely dotted](.56,1.56) rectangle (6.44,5.44);
\draw[black,dashed](-.5,4)--(6.55,4);
\foreach \x in {0,...,6}{\node[font=\small,text=black] at (\x,.25){\x};}
\foreach \y in {1,...,7}{\node[font=\small,text=black] at (-.82,\y){\y};}
\foreach \x/\y/\i in {3/4/1,5/4/2,5/6/3,5/2/4,4/3/5,2/3/6,4/5/7,2/5/8,3/1/9,3/7/10,1/3/11,1/5/12,0/4/13,4/4/14,2/2/15,2/6/16,4/2/17,4/6/18,2/4/19,6/4/20,5/3/21,5/5/22,3/3/23,3/5/24}
{\ifnum\i=11
  \node[circle,draw=black,very thick,double,fill=white,inner sep=0pt,minimum size=16pt,font=\sffamily\bfseries\small] at (\x,\y){\i};
\else
  \node[circle,draw=black,fill=white,inner sep=0pt,minimum size=16pt,font=\sffamily\small] at (\x,\y){\i};
\fi}
\node[anchor=west,text width=6.2cm,align=left] at (7.25,3.8){
\small\refstepcounter{figure}\textbf{Figure \thefigure.} The dotted box marks the initial
rectangle. Numbers are deletion times, starting after the relocations. The horizontal line
is the mirror before deletion 1.\\[8pt]
The double circle marks the only charged deletion, \textbf{step 11}. Its partner at $(1,5)$
goes next, restoring reflection in $y=4$.};
\end{tikzpicture}
\end{center}
\noindent For a direct check, put $H:y=4$, $V:x=3$, $W:x=4$, and $B_j:x+y=j$. The following
are witnesses \emph{after} the indicated deletions. A dash records the one asymmetric state.
\begin{center}
\small
\begin{tabular}{@{}cl@{}}\toprule
Deletions & Witnesses in order\\\midrule
1--8 & $H,\ H,\ B_7,\ V,\ B_7,\ V,\ B_7,\ V$\\
9--16 & $V,\ H,\ \text{---},\ H,\ H,\ H,\ B_8,\ W$\\
17--24 & $W,\ H,\ H,\ H,\ B_8,\ V,\ V,\ H$\\\bottomrule
\end{tabular}
\end{center}
\noindent After moves 1 and 5 and deletion 11, the sites $(2,2)$ and $(4,2)$
are still occupied. Their images under any mirror would be lattice points
two units apart, hence horizontally or vertically aligned. Thus the mirror
must be horizontal, vertical or diagonal and must preserve the bounding box.
The three boxes, in order, are
\[
 [1,6]\times[2,6],\qquad [0,6]\times[1,6],\qquad [0,6]\times[2,6].
\]
None is square, so only the two midlines need checking. Both fail on
$(6,2)$ after move 1 and on $(6,5)$ after move 5. After deletion 11 the
vertical and horizontal midlines send $(5,3)$ and $(1,5)$, respectively,
to the missing site $(1,3)$. The total cost is therefore three.

\head{Bounds with relocations.}
Proposition~\ref{lb} in Appendix~\ref{sec:certificate} excludes schedules
of cost at most one, even with arbitrary destinations in the plane.
Together with Theorem~\ref{tea} and the construction above, this gives
\[
           2\le F(4,6)\le 3 < 5 = D(4,6).
\]
\clearpage
\begingroup
\setlength{\parskip}{1pt}
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\subsection{How the cost is divided}\label{sec:division}
Let $a,b$ count charged relocations and deletions, respectively.
Section~\ref{sec:sixmoves} gives $(a,b)=(2,1)$. For $(1,2)$, keep the
same coordinates, encode $(x,y)$ as $10x+y$ and make seven moves
\[
 12\to36,\quad62\to46,\quad52\to26,\quad34\to04,\quad
 63\to05,\quad32\to31,\quad36\to37.
\]
After move 2 the mirror is $x=\frac{7}{2}$, after moves 3 and 4 it is
$y=4$, and after moves 5--7 it is $x=3$. Delete in the following order,
reading across each line.
\[
\begin{array}{rrrrrrrrrrrr}
\mathbf{05}&65&14&54&23&25&43&45&04&31&37&44\\
\mathbf{13}&15&22&26&24&42&46&64&33&35&53&55  .
\end{array}
\]
For entries in regular type, use $y=4$ except after
deletions $5,7,10$ (use $y=x+1$), $15$ (use $x+y=8$) and
$18,21,23$ (use $y=x$).

\head{The three charges.}
After move 1 and deletions 1 and 13, the sites $22$ and $42$ are
both occupied. As in Section~\ref{sec:sixmoves}, it suffices to test
the mirrors of the axis-aligned bounding box. After move 1 and deletion 13 this box is
$[1,6]\times[2,6]$. Both midlines fail on $62$ in the first case
and on $15$ in the second. After deletion 1 the box is
$[0,6]\times[1,7]$. Its four mirrors send $65$ to $05,63,47,21$,
all absent. This gives $(a,b)=(1,2)$.

\begin{thm}[Computer-assisted]\label{split}
On $G_{4,6}$ the minimum total cost subject to $a\le1$ is three.
Any schedule of total cost at most two must have $(a,b)=(2,0)$
and a symmetric board immediately before the first deletion.
\end{thm}
\begin{proof}
No first relocation is free. Theorem~\ref{escape} rules out a new mirror,
and neither old mirror contains a site to move. Thus $a=0$ gives
$b\ge D(4,6)=5$. For $a=1$, Appendix~\ref{sec:reverse} excludes $b\le1$
for both symmetric and asymmetric endpoints. The construction above
attains three. For $(a,b)=(2,0)$ the same appendix excludes an asymmetric
endpoint by testing the board after the first deletion.
\end{proof}
\subsection{How many relocations does cost two require?}\label{sec:distance}
Return to the original coordinates. Write $G=G_{4,6}$ and recall that
$Z_{24}$ consists of symmetric 24-point sets admitting a free deletion order.
\begin{prop}[Computer-assisted]\label{near}
Every $C\in Z_{24}$ satisfies $|G\cap C|\le16$.
\end{prop}
\begin{proof}
Appendix~\ref{sec:overlap} rules out $|G\setminus C|=0,\ldots,7$,
allowing the points outside $G$ to lie anywhere in the plane.
\end{proof}

\begin{cor}[Computer-assisted]\label{eight}
Any schedule of cost two on $G_{4,6}$ requires at least eight relocations.
Exactly two are charged and every deletion is free. With a limit of six
or seven relocations, the minimum cost is three.
\end{cor}
\begin{proof}
By Theorem~\ref{split}, a schedule of cost two has cost split $(2,0)$
and ends its relocation phase at some $C\in Z_{24}$.
Proposition~\ref{near} gives $|G\setminus C|=24-|G\cap C|\ge8$.
Each relocation vacates at most one grid site, so at least eight
are necessary, at least six of them free. Proposition~\ref{lb} rules out
lower costs. Section~\ref{sec:sixmoves} attains cost three with six moves.
\end{proof}

\head{Reachability.}
Consider relocation sequences from $G$ of total cost two ending
at the first symmetric state $X$ after the second charge. By
Theorem~\ref{split}, $F(4,6)=2$ exactly when some such $X$ can reach
$Z_{24}$ by zero or more free relocations. In any such solution, $X$ must be covered
by one of the 922 templates in Appendix~\ref{sec:reverse} and satisfy
$K_{24}(X)=\varnothing$ by Proposition~\ref{prop:invariant}.
The overlap bound applies at the last relocation, possibly many free
moves later.
\endgroup
\clearpage
\section{Related work and remaining questions}
\label{sec:literature}
\head{Symmetry of a single set.} Highnam~\cite{highnam} gives an $O(N\log N)$ algorithm for
finding all mirror symmetries of a planar point set. The algorithm uses the centroid and a
circular pattern of polar data. Subsets of a single board may have different centroids.
Section~\ref{sec:projections} gives a common list of candidate mirrors.
Section~\ref{sec:subsets} explains how this list can be used to mark all symmetric subsets. Brass~\cite{brass} studies maximum-cardinality
symmetric subsets. In our reflection setting, finding a large symmetric subset controls one
target. Bormashenko~\cite{bormashenko} studies symmetry after random deletions.
MASP optimizes a whole chain of nested sets.

\head{Pill packets.} A 2024 Mathematics Stack Exchange question~\cite{rake} asks whether one
can empty a rectangular blister pack one pill at a time while retaining some symmetry at
every step. Its discussion includes rotations and symmetries of the packet. In the 2025 ICPC
Tehran regional problem \emph{Symmetric Blister Pack}~\cite{icpc}, the input is a partially
depleted grid. Its objective is to restore either central horizontal or central vertical
symmetry with as few additional removals as possible. These are close recreational and
contest precedents. Here each asymmetric intermediate state incurs a cost and the mirror may
move with the remaining points.

\head{Coin puzzles.} Demaine et al. ~\cite{coins}
study reachability by moving one coin to a site adjacent to at least
two others. Galliot et al. ~\cite{coinsupdate} revisit
the square-grid case and revise a sufficient condition. In MASP-R,
a point may move to any unoccupied position in the plane. The move
is free exactly when the resulting configuration has a mirror.
Section~\ref{sec:graph} studies such moves between symmetric configurations.

\head{Reconfiguration.} The survey by van den Heuvel~\cite{heuvel} describes problems in
which elementary moves connect feasible configurations. In our setting, intermediate states
may violate a condition at a price. Once the relocation endpoint is
fixed, the possible deletions form a finite acyclic graph. The relocation
phase has cycles and uncountably many possible destinations. An exhaustive
search on a larger integer board would therefore provide constructions, but would need a
separate reduction to certify a lower bound.

\subsection*{Open problems}
\begin{enumerate}
\item Determine $D(4,n)$ for arbitrary $n$. Does $\frac{D(4,n)}{n}$ have a limit?
\item For fixed $m\ge3$, does $\frac{F(m,n)}{n}$ converge as
$n\to\infty$? If so, what is its limit?
\item Is $F(4,6)$ two or three? Can relocations of total cost two take
$G_{4,6}$ to a member of $Z_{24}$?
\item Can one decide connectivity between two algebraic vertices of
$\mathcal G_k$?
\item Is there a computable function of $m,n$ bounding the minimum
number of relocations in an optimal schedule? Can one bound the
distance of its destinations from the grid by a computable function?
Would restricting destinations to $\mathbb Z^2$ preserve $F$?
\end{enumerate}

\head{Supplementary material.}
Appendix~\ref{sec:chaincode} contains the complete code
for the longest-chain computation in Theorem~\ref{tea}.
The source code for Table~\ref{tab:costs} and the computations
in Appendices~\ref{sec:certificate}--\ref{sec:overlap}
is available at \url{https://github.com/etsurin/tea-bottles-etsurin}.
\head{Use of generative AI.} OpenAI's GPT-6.3-Astra assisted with the literature search,
proof development, verification code, and drafting of this note.

\clearpage
\appendix
\section{Computing the longest chain}\label{sec:chaincode}
For Theorem~\ref{tea}, the following Python program encodes $(x,y)$ by bit $4x+y$ and a mirror by
$2(ax+by)=c$. A pair belongs to one orbit if its midpoint lies on the
mirror and its difference is normal to it. Equal indices give fixed points.

The list \texttt{layers[k]} stores the sets of height $k$. A proper subset
of an $s$-point set has height at most $s$, so the search starts at $s$
and stops at the first layer containing a subset. Equal-sized sets already
processed are distinct and cannot pass the test. The last loop checks
Figure~\ref{fig:deletionorder}. Read each column from bottom to top,
starting with the leftmost column, to obtain the list \texttt{order}.
\begin{Verbatim}[fontsize=\codesize]
from itertools import product, combinations
from math import gcd
if not __debug__: raise RuntimeError("Assertions disabled")

grid = list(product(range(6), range(4)))
axes = set()
for (x, y), (u, v) in combinations(grid, 2):
    for a, b in [(x-u, y-v), (y-v, u-x)]:
        c = a*(x+u) + b*(y+v)
        d = gcd(a, b, c)
        if (a, b) < (0, 0):
            d = -d
        axes.add((a//d, b//d, c//d))

symmetric = set()
for a, b, c in axes:
    unions = [0]
    for i, (p, q) in enumerate(grid):
        for j in range(i, 24):
            r, s = grid[j]
            if a*(p+r)+b*(q+s) == c and a*(q-s) == b*(p-r):
                orbit = (1 << i) | (1 << j)
                unions += [mask | orbit for mask in unions]
    symmetric.update(unions)

layers = [[] for _ in range(26)]
for mask in sorted(symmetric, key=int.bit_count):
    k = mask.bit_count()
    while k and not any((u & mask) == u for u in layers[k]):
        k -= 1
    layers[k+1].append(mask)

height = max(k for k, layer in enumerate(layers) if layer)
assert (len(axes), len(symmetric), height) == (236, 31138, 20)
assert (1 << 24) - 1 in layers[height] and 25 - height == 5

# Entry 4*x + y gives the deletion time at (x, y).
order = [20,24,19,11, 23,18,22,15, 17,21,16,12,
         10,14,13,9, 1,5,6,2, 3,7,8,4]
mask = (1 << 24) - 1
charged = []
for t in range(1, 25):
    mask ^= 1 << order.index(t)
    if mask not in symmetric:
        charged.append(t)
assert charged == [1, 3, 5, 7, 12]
print(len(axes), len(symmetric), height, 25 - height, charged)
\end{Verbatim}
\clearpage
\section{A finite certificate for MASP-R on the 4 by 6 grid}
\label{sec:certificate}
\begin{prop}[Computer-assisted]\label{lb}
No schedule for $G_{4,6}$ has total cost at most one.
\end{prop}
The routine \texttt{run} in \texttt{verification.py} constructs templates
covering the symmetric states reachable at cost at most one.
Only the forced points are represented by integer coordinates.
The other points may have arbitrary real coordinates. We give the coverage argument so the role of the finite calculation is
explicit.

\head{Symmetric checkpoints.} Retain every symmetric state, including the start and the
empty set. With budget one, successive checkpoints $C,C'$ are separated by $k=1$ or $2$
operations, costing $k-1$. In particular
\[
 |C\setminus C'|\le k,\qquad |C'\setminus C|\le k,\qquad |C|,|C'|\le24.
\]
If $k=1$ and both differences have size one, the operation was a relocation and both sets
have size 24. This uses the order of the two phases.

\head{Representation.} A template $(S,\mathcal L,r)$ requires $S\subseteq C$, where $S$ is a
set of lattice points. The first line $A$ of $\mathcal L$ witnesses $C$ and $S$. The list
consists of $A$ and possibly one perpendicular line. At most $r$ points of $C\setminus S$
lie off their union $U$. We start with the whole rectangle, its vertical midline, and $r=0$.
Translations by integer vectors and symmetries of the coordinate square identify equivalent
templates. If $k=1$ and $A$ also witnesses $C'$, the changed positions must lie on $A$ and
the same template suffices. The stored core is always disjoint from $A$.

\head{Limiting the next line.} For a candidate next witness $B$ put $M=\rho_B S\setminus S$.
At most $k$ required images disappear because their originals are removed. All the others,
together with the surviving points of $S$, must fit in $C'$. At most $k$ images can be new
and at most $r$ old extras lie off $U$. Hence
\[
 |S|+|M|\le24+2k,\qquad |M\setminus U|\le r+2k.
\]
For this budget, \texttt{run} checks $2|S|-24-2k\ge2$ at the largest
allowed $k$ for each processed template. Consequently $S\cap\rho_B
S$ contains at least two points. The line either fixes two of them or interchanges a pair.
This finite list includes arbitrary slopes. The routine \texttt{check} excludes every slope
other than horizontal, vertical and the two diagonals using the inequalities above. The
remaining lines have equations $2x=c$, $2y=c$ or $x\pm y=c$ with integer $c$, bounded by the
extrema on $S$. Thus subsequent forced images are again lattice points.

\head{Closing the forced sets.} Start with $X=S$ and $Y=\varnothing$ inside $C,C'$
respectively. For each forced point on just one side, branch on whether it is present on the
other. If present, add it and its image under the other side's reflection. Otherwise record
its absence there. Recurse until all differences are recorded, rejecting contradictions,
size violations and excess off-line points.
\clearpage
At a leaf let $R=X\setminus Y$, $P=Y\setminus X$. Each has at most $k$ points and the
recorded differences are absent from the opposite full set. The search is finite because
each branch adds a forced point or records a difference. A genuine transition follows at
least one branch. In particular, if two forced points form a $B$-pair, dropping one from
$C'$ requires dropping both. This explains the paired-removal pruning in \texttt{rec}.

\head{Residual symmetries.} Put $I=C\setminus X$ and $J=C'\setminus Y$. These sets are
respectively $A$- and $B$-symmetric. If $k=1$ and $|R|=|P|=1$, then $I=J$ has size $24-|X|$.
Distinct parallel mirrors would generate a nonzero translation, forcing this finite residual
set to be empty. Mirrors at $45^\circ$ generate a quarter-turn, so its size must be $0$ or
$1$ modulo four. After pruning, \texttt{run} asserts that every output
of \texttt{step} has a nonempty core and a horizontal or vertical witness.

\head{Updating the bound.} Store $T=Y\setminus B$ and let $\mathcal L'$ consist of $B$ and
any old line perpendicular to $B$. Its union $U'$ is $B$-invariant. At most
\[
                 b=r-| (X\setminus S)\setminus U |+k-|P|
\]
points of $J$ lie outside $U$. Indeed, the residual points are either old extras in $I$ or
among at most $k-|P|$ new positions. If an old line is dropped, it is parallel to $B$ and
distinct from it. Each point on that dropped line outside $U'$ has a distinct $B$-partner
outside $U$. Thus $|J\setminus U'|$ is bounded by $2b$ in that case, and by $b$ otherwise.

Cap the bound by $24-|Y|$ and round down to an even number, since every point counted has a
distinct $B$-partner. If $A\perp B$, $k=1$, and either difference is exhausted, $I$ and $J$
outside the two axes are nested and differ by at most one point. Both sizes are even, so
those portions coincide. Their common size is divisible by four by the two reflections. This
gives the final rounding in the code. Since $Y\setminus T$ lies on $B$, the resulting
template covers $C'$.

\head{Finite check.} Closing the zero-cost transitions at each budget gives the following
counts, counting templates cumulatively up to isometry as above.
\begin{center}
\begin{tabular}{ccc}\toprule
Budget & Templates & Smallest forced set\\\midrule
0&3&24\\1&65&14\\\bottomrule
\end{tabular}
\end{center}
No template contains the empty state. This proves Proposition~\ref{lb} subject to the
reported finite check. The computation in \texttt{run} uses exact integer
arithmetic. Appendix~\ref{sec:reverse} examines the cost split and the
first symmetric return. Appendix~\ref{sec:overlap} bounds the overlap
with the grid at the start of a free deletion order.

\clearpage

\section{Testing the cost split}\label{sec:reverse}
The routine \texttt{audit} in \texttt{verification.py} tests the cost splits
in Theorem~\ref{split}. The separate routine \texttt{recovery} counts templates
for the reachability question in Section~\ref{sec:distance}.

\head{Forced deletions.}
At the start of a deletion test, let $S$ be forced in a board of
size $M$, with $h=M-|S|$ unknown extras. At most $r$ extras lie off
the given union $U$ of zero, one or two supporting lines. When an
initial witness $A$ is specified, both $S$ and the board are
$A$-symmetric. Observe the board only just after each deletion of a
forced point. Ignoring all charges between observations can only
enlarge the set of candidate schedules.

At a record with forced remainder $T$, a witness $\ell$ requires
$D_\ell=\rho_\ell T\setminus T$ among the surviving extras. If $W$
is required at the next record, monotonicity of deletion requires
\[
              V=W\cup D_\ell\cup(\rho_\ell W\setminus T)
\]
now. Alternatively spend one unit and take $V=W$. In \texttt{fast},
the recursion considers the next forced deletions and returns
requirements as it unwinds. It can stop as soon as the empty
requirement is obtained. The last record has $T$
empty and needs no extras. An empty family rejects a branch, whereas
a family containing the empty set imposes no further condition.

For initial feasibility put $N(V)=V\cup\rho_A V$ if $A$ is given,
and $N(V)=V$ otherwise. The set $Q$ reserves positions required in
the initial board by earlier records. Reject if $Q\cup N(V)$ meets
$S$, exceeds $h$ points or has more than $r$ points off $U$.
Pass $Q\cup N(D_\ell)$ to the child of a free branch. Reservations
need not survive to the child record. Inclusion-minimal alternatives
suffice because every update is monotone in $W$. Inductively any
real completion leaves at least one returned requirement contained
in its actual surviving extras.

\head{Arbitrary angles.}
If $|T\cap\rho_\ell T|\ge2$, the pair enumeration of
Appendix~\ref{sec:certificate} applies. An axis generated by $u$ pairs
accounts for at most $2u+1$ matched points, counting exchanged pairs
and pairs of fixed points. At least $|T|-h$ matches are necessary.
With at most one match, $|T|-h<2$ and at least $|T|-1-r$ points
of $T$ lie on $\rho_\ell U$. The function \texttt{cover} computes
the maximum number on two perpendicular lines. For three or more
covered points one line contains a pair, and the best perpendicular
line follows by counting projections. Whenever both tests allow low
overlap, the recursion immediately returns an empty requirement.
This relaxation retains every actual continuation.

\head{Refinement.}
At the root try every first forced deletion. For each nonempty
initial requirement, promote its points to forced points, subtract
the off-support usage and repeat. The program checks integrality
before promotion and aborts on an unresolved empty root requirement.
If a promotion fills the board, \texttt{reject} calls the memoized
deletion search \texttt{d}.
No integrality assumption is made on the unknown extras.

\head{One charged relocation.}
An asymmetric endpoint must follow just one move, since no initial
move is free. Up to rectangle symmetry there are six choices of
source. Force the 23 unchanged points and allow one arbitrary extra.
For symmetric endpoints use all 65 templates of
Appendix~\ref{sec:certificate}, even those introduced by deletion
branches. With $M=24$ and deletion budget one, all six and all 65
are excluded. One of the 65 requires refinement.

\clearpage
\head{An asymmetric last relocation.}
With two charged moves and free deletions, an asymmetric last move
must be followed by a symmetric 23-point board. The gap from the
previous symmetric state consists of $k-1$ charged moves and one
deletion, $k=2$ or $3$. For $k=3$ start at the grid. For $k=2$ take
the 62 templates first reached at budget one. A return to a congruent grid after one charge
would leave a solution of cost at most one from that grid, already excluded.
All zero-budget templates force a congruent grid.

At least $|S|-k$ forced points survive. If at most one point of $S$
reflects into $S$, necessarily
\[
 2(|S|-k)-23<2,\qquad
 \operatorname{cover}(S)\ge |S|-k-1-(k-1)-r .
\]
Indeed the surviving points and their reflected copies fit in 23
positions, and at most $k-1$ partners are new. The program checks
that the inequalities never hold together. Apply the earlier closure,
keeping $Y$ in full, $|Y|\le23$, $|P|\le k-1$. Use the old supports,
the new witness $B$ and the allowance
\[
 r'=r-|(X\setminus S)\setminus U|+k-1-|P|.
\]
The routine \texttt{audit} collects 1,279 distinct records
$(Y,\mathcal L,r',B)$ before rounding. When testing a record with
$B\in\mathcal L$, it rounds $r'$ down to an even number since the old
union is $B$-invariant and extras off it are paired.
The zero-budget deletion test rejects all 1,279 records, two after refinement.

\head{First symmetric return on 24 points.}
For a relocation sequence of cost two with a symmetric endpoint,
\texttt{recovery} considers the gap ending at the first symmetric
return after the second charge.
Consecutive charges give $k=3$ relocations from $G$. Separated charges
give $k=2$ from a cost-one checkpoint. In both cases the last relocation
is free. The same exclusion of a return to the grid applies to a
putative solution. If $2|S|-24-2k<2$, the inputs have $|S|=14$,
$k=2$, $r=0$ and two supports. At most one match would require
$14-1-2k=9$ points on the reflected cross. No line contains eight,
so each arm contains a pair. The routine \texttt{check\_overlap}
enumerates perpendicular secants covering nine or more points.
In every case their intersection differs from the old center, so
the bisector of the two centers is forced. Direct reflection then
gives at least two matches, a contradiction.

For a horizontal or vertical witness use the update of
Appendix~\ref{sec:certificate}. For a diagonal witness, retain both old
supports if the reflection interchanges them. In all other diagonal
cases drop the old supports and double the residual allowance.
Each residual point on a dropped support off the new diagonal has a
partner outside the old union. Indeed a diagonal reflection sends a horizontal line to a
vertical one and conversely. A point and its image on the same old
line must be fixed, and mapping between distinct old supports would
interchange those lines. The single-support case follows as well.
The new list can now have three lines. No further closure is taken.
The two families below are counted after the normalization in
\texttt{can}. The shared templates occur in both families.
\[
\begin{array}{lrrrr}
\toprule
 &\text{Consecutive}&\text{Separated}&\text{Shared}&\text{Union}\\
\midrule
\text{Templates}&48&902&28&922\\
\bottomrule
\end{array}
\]
The routine \texttt{recovery} checks by assertion that 139 templates
in the union have a diagonal witness and that the smallest core has
ten points. These counts describe an overestimate at one checkpoint.
They neither count realizable boards nor bound the subsequent free
moves.
\clearpage
\section{Bounding the overlap with the original grid}\label{sec:overlap}
We prove that the search in \texttt{overlap.cpp} covers all cases
needed for Proposition~\ref{near}. Write $G=G_{4,6}$.
\head{Initial templates.}
For $t=|G\setminus C|\le7$, write $U=G\cap C$ and
let $A$ be a mirror of $C$. Then $|G\setminus\rho_A G|\le2t$,
since at most $t$ points of $U$ reflect outside $G$. There are at least
ten matched grid sites. Two matched sites exchanged by the reflection,
or two fixed sites, generate $A$ by their bisector or their joining line.

The program checks that all axes passing this loss bound are horizontal,
vertical or diagonal. Up to the midline reflections one can take
$2x=c$ with $c\le5$, $2y=c$ with $c\le3$, or $2(x+y)=c$ with $c\le8$.
It enumerates the $t$ holes, requiring reflected grid pairs to agree
in membership and at most $t$ mandatory images outside $G$.
Set $T=U\cup\rho_A U$ and $h=24-|T|$. Initially and after each refinement,
$T$ is forced and $A$-symmetric. The $h$ unassigned sites are arbitrary
real points outside $G\cup T$ and form an $A$-symmetric set.

\head{Records and refinement.}
Record the board just after each deletion from $T$, ignoring all other
charges. At a record with forced remainder $V$, any mirror $B$ requires
$D=\rho_B V\setminus V$ among the surviving extras.
When $D$ is empty, try all next forced deletions. Otherwise
$D\cup\rho_A D$ must be present among the initial extras. Reject if this
union meets $G\cup T$ or has size greater than $h$. In all other cases
add it to $T$ and restart the entire test with the larger forced set.
Restarting may accept more branches than continuing with the same
history. It cannot discard a valid completion. Each branch strictly
enlarges $T$ or reduces $V$ at fixed $T$, proving termination.
The cache key is $(A,T)$ at a restart and $V$ within one test.

A return value of \texttt{false} from \texttt{Test::run} excludes a
completion. A return value of \texttt{true} signals an unresolved case
and halts the verification. A repeated key cannot be an ancestor along the current
branch, since the forced set grows at a restart and the record set
shrinks between restarts. Thus every previously visited key used
for pruning has already been excluded.

\head{Ordinary overlap.}
If $|V\cap\rho_B V|\ge2$, generate $B$ from pairs of $V$ as above.
A line generated $r$ times matches at most $2r+1$ points, since
each exchanged pair generates it and all pairs of fixed points do too.
A line with $2r+1<|V|-h$ is therefore impossible.
\clearpage
\head{Low overlap.}
The verifier returns \emph{unresolved} whenever $|V|\le 2$ or $|V|\le h$.
If $|V|>h+1$ at least two matches are forced. For $|V|=h+1\ge3$,
in addition to the ordinary case, there may be exactly one match.
It must be a fixed point $p$. With $Q=V\setminus\{p\}$, the $h$
images $\rho_B Q$ use every initial extra. They form an $A$-symmetric
set. Hence $Q$ has mirror $L=\rho_B(A)$ and
\[
                \operatorname{dist}(p,L)=\operatorname{dist}(p,A).
\]
Enumerate $p$ and each possible $L$ from pairs in $T$, checking symmetry
of $Q$ and this distance equality. Write $p_L,p_A$ for the two orthogonal
projections. Because $B$ fixes $p$ and interchanges the two lines, it
must interchange the projections.
\begin{itemize}\setlength\itemsep{1pt}
\item If $p_L\ne p_A$, their perpendicular bisector is the only possible $B$.
\item If both feet coincide and $L\ne A$, the program returns
\emph{unresolved} and leaves the angle open.
\item For $L=A$, a reflection preserving that line either has axis $A$
or is perpendicular to it. The former preserves $Q$, impossible with
just one match. The latter is determined by $p$.
\end{itemize}
For a remaining candidate, reject any image in $G\cup T$ and otherwise
restart on $T\cup\rho_B Q$ of size 24. This covers arbitrary real
destinations. The program never needs to round a coordinate.

\head{Exact arithmetic and template counts.}
A mirror is stored as $2(ax+by)=c$ with primitive integer coefficients.
Reflection uses rational coordinates. Integer conversions on required
sites have assertions, including after normalization of the enlarged
requirement. An unexpected denominator aborts the computation, and
an oversized normal in the low-overlap test returns \emph{unresolved}.
Neither event occurs for $0\le t\le7$.

The signed arithmetic fits in 32 bits. The constructor checks that
both coordinates of every forced point have absolute value at most
25. Thus a line from a pair has $|a|,|b|\le50$ and $|c|\le5{,}000$.
For a retained initial mirror $A$ the respective bounds are $1,1,16$.
For a retained mirror, the bounds in \texttt{low} are $|m|\le10{,}000$, $|n|\le116$,
$e\le5{,}000$ and $f\le2$ in the notation of the code.
The squared-distance products are at most $2\cdot10^8$.
The scaled normal components are at most $1{,}580{,}000$ in absolute
value, so even the unnormalized offset is at most $158{,}000{,}000$.
After normalization, the program checks that the absolute normal
components are at most 250 before reflecting any point in this line.
The corresponding offset is at most $25{,}000$ in absolute value.
In \texttt{reflect}, a point reflected in this line therefore has
numerators of magnitude at most $15{,}625{,}000$. For an ordinary
line from a pair the bounds are $625{,}000$ on the numerators and
$5{,}000$ on the denominator. A subsequent reflection in $A$ then
has numerators of magnitude at most $3{,}830{,}000$.
\begin{center}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Holes $t$ &0&1&2&3&4&5&6&7\\
\midrule
Initial templates &2&0&30&104&1,114&5,324&18,224&49,868\\
Unresolved &0&0&0&0&0&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
These are counts of initial axis and hole-set choices after the stated
axis reduction. They do not count distinct realizable boards. This
calculation gives no upper bound on the number of free relocations.
\end{document}